\documentclass[11pt,letterpaper]{article}
\usepackage[letterpaper,textwidth=6.34in,textheight=9.23in,top=.865in,footskip=28pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,xcolor,booktabs}
\definecolor{cross}{RGB}{21,83,167}
\definecolor{source}{RGB}{0,108,78}
\definecolor{web}{RGB}{116,46,149}
\usepackage[colorlinks,linkcolor=cross,citecolor=source,urlcolor=web,
 breaklinks=true,pdfauthor={twinheterodox},
 pdftitle={Rational subsums for a typical Mersenne shift},
 pdfsubject={Measure, category and Hausdorff dimension of shifts in reciprocal Mersenne sums}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\R}{\mathbb R}
\newcommand{\Q}{\mathbb Q}
\newcommand{\N}{\mathbb N}
\newcommand{\HH}{\mathcal H}
\begin{document}
\begin{center}
{\fontsize{18}{22}\selectfont\bfseries Rational subsums for a typical Mersenne shift\par}
\vspace{9pt}
{\large twinheterodox\par}
{\small Prepared with Codex\par}
\end{center}

\begin{abstract}
Can infinitely many distinct terms \(1/(2^n-t)\) add up to a rational
number? Two meanings of a typical shift \(0<t<2\) give opposite answers.
We prove that for Lebesgue almost every \(t\), all sufficiently late
halvings \(x/2^m\) of each positive real \(x\) algebraic over \(\Q(t)\)
have a unique infinite representation. For a topologically generic \(t\),
we prove that every infinite subsum is transcendental over \(\Q(t)\).
We show that the shifts with no infinite rational subsum have Hausdorff
dimension \(1/2\) in every open subinterval. For a uniformly chosen shift,
the probability that at least one of \(2^{-m},2^{-m-1},\ldots\) lacks
an infinite representation is asymptotic to \((24/35)4^{-m}\).
\end{abstract}

\section{One choice for the whole series}

Choose \(t\) uniformly between 0 and 2. From the list
\[
        \frac1{2-t},\qquad \frac1{4-t},\qquad
        \frac1{8-t},\qquad \frac1{16-t},\qquad\ldots
\]
can we pick infinitely many terms that add up to a rational number?
Yes, with probability one. In fact, for almost every \(t\), we can
obtain all but finitely many of the numbers \(1/2,1/4,1/8,\ldots\)
this way.

Now suppose we choose \(t\) by specifying it more and more precisely.
However small the interval we have reached, we can pass to a smaller
closed interval of positive length throughout which we cannot make
\(1/2\). Inside that interval we can rule out \(1/4\) in the same way.
Working through a list of all positive rationals and letting the
interval lengths tend to zero, we obtain a shift \(t\) for which no
selection of terms, finite or infinite, adds up to a positive rational
number.

Erd\H{o}s considered reciprocals of \(a^n-1\) for integer bases \(a\ge2\)
\cite[p.~222, (2)]{E68}. At \(t=1\) we have his base-two question
\cite[p.~62, (iii)]{EG}, \cite{Bloom}. Is \emph{every} infinite subsum
irrational? Here every finite subsum is rational. For most shifts
even the first term is irrational. We can preserve the arithmetic
distinction by using the field generated by any one term,
\[
                  \Q(t)=\Q\bigl(1/(2^n-t)\bigr)
                  \qquad n\ge1.
\]
This field contains every finite sum and specializes to \(\Q\) at 1.

Write \(\N=\{1,2,\ldots\}\) and \(F_A(t)=\sum_{n\in A}(2^n-t)^{-1}\)
for \(A\subseteq\N\). A representation of \(y\) is a choice of \(A\) with
\(F_A(t)=y\). It is infinite if \(A\) is infinite. A set is \emph{residual}
if it contains a dense countable intersection of open sets.

\begin{theorem}\label{thm:main}
The following statements hold on \(0<t<2\).
\begin{enumerate}
\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item For Lebesgue almost every \(t\), for every positive real \(x\)
algebraic over \(\Q(t)\), there is an \(m_0(t,x)\) such that for every
integer \(m\ge m_0(t,x)\), \(x/2^m\) has a unique representation and
it is infinite.
\item The shifts for which every infinite subsum is transcendental over
\(\Q(t)\) form a residual set.
\item In every nonempty open subinterval of \((0,2)\), the set in
\textup{(ii)} and the set where \textup{(i)} fails both have Hausdorff
dimension \(1/2\). The same holds for the shifts with no infinite
rational subsum and for those with no infinite subsum in \(\Q(t)\).
\end{enumerate}
\end{theorem}

For example, part~(i) applies simultaneously to \(1\), \(t\), \(\sqrt{t}\)
and \(1/(2-t)\). The selection may change with the target and with each
halving. On the residual set in part~(ii) none of these halvings has
an infinite representation. The case \(t=1\) remains open.

\begin{theorem}\label{thm:law}
For \(t\) uniform on \((0,2)\), let \(D_m\) be the event that \(2^{-m}\)
has no infinite representation. As \(m\to\infty\),
\[
       \Pr(D_m)\sim\frac{18}{35}\,4^{-m},
       \qquad
       \Pr\Bigl(\bigcup_{j\ge m}D_j\Bigr)\sim\frac{24}{35}\,4^{-m}.
\]
\end{theorem}

Where do the failures occur? A single shrinking interval just to the
left of \(3/2\) accounts for a limiting fraction \(35/48\) of the
failures at \(2^{-m}\). Each time we halve the target, this interval
moves by much more than its width. This helps explain why the second
probability is asymptotic to the sum of the individual probabilities.

\subsection{Why the two answers can coexist}

At \(t=0\) the list gives ordinary binary expansions. For instance,
\(1/4\) can be made with the second term or with everything after it.
As \(t\) increases from zero, the second term grows faster than the whole tail.
A gap opens between the two sums, and every point strictly inside
it is lost. At \(t=1\) the upper endpoint is \(1/3\).
Increasing \(t\) a little more puts \(1/3\) inside the gap. For
example, at \(t=9/8\) the second term is \(8/23\), while
\[
        \sum_{n\ge3}\frac1{2^n-9/8}
         \le\frac{64}{55}\sum_{n\ge3}2^{-n}
         =\frac{16}{55}<\frac13<\frac8{23}.
\]

At the \(n\)th decision, \(2^{n-1}\) gaps open in this way. Their
labels are the points where the two expansions agree at \(t=0\),
the odd multiples of \(2^{-n}\) in \((0,1)\). These labels are spaced
\(2^{1-n}\) apart. At a positive shift, even adjacent labels can give
widely separated gaps. For \(n\ge2\), the labels \(1/2\pm2^{-n}\)
give gaps on opposite sides of the first gap.

On compact intervals of positive shifts the gap lengths are of order
\(4^{-n}\), the square of the \emph{label} spacing up to a constant.
This suggests the dimension \(1/2\). To measure lengths on the parameter
axis we also need to know how fast a gap moves. A gap made from late
terms moves very slowly, and a moving target can travel alongside it.

We first describe the gaps and compute the probabilities in
Theorem~\ref{thm:law}. We then give a covering argument for the shifts
where infinitely many halvings fail. For the reverse bound we must
exclude algebraic values for all infinite selections at once. There
are uncountably many selections. We group them by finite prefixes,
using derivatives to separate a moving target from sums that touch it
tangentially.

\subsection{Related problems}

Kakeya \cite[p.~251]{Kakeya} compared terms with their tails to decide
when subsums fill an interval. Nitecki \cite[Theorem~4]{Nitecki} credits
Hornich \cite{Hornich} with the Cantor set and measure conclusions
when every term exceeds its tail.
For the Mersenne reciprocals, Kova\v{c} and Tao
\cite[Remark~4.1]{KT} and Cook \cite[Theorem~1.8 and Remark~1.10]{Cook}
discuss the Cantor set of subsums at \(t=1\). Its length is one.
Length alone leaves open which rational points it contains.

An earlier construction \cite[Theorem~1]{Fixed} changes a sparse set
of denominators from \(2^n-1\) to \(2^n-2\). A single list then represents
every sufficiently late halving of each positive rational. Here we allow
only one common real shift. We can vary it within any open interval,
measure the set of successful choices and ask for targets in the field
generated by the terms.

Jiang, Kong and Li \cite[Corollary~1.3 and Remark~1.4]{JKL} varied
the contraction ratio in a digit expansion. For a fixed target in
\((0,1)\) the successful parameters in their family have measure zero
and full Hausdorff dimension. Almost every parameter excludes all
positive rationals. In our family the leading binary scale stays fixed. The scale on which the two expansions
of a dyadic point separate will determine the dimension of the exceptional
shifts. The lower bound uses the ideas of mass transference and large
intersection \cite{BV,Durand,He}. We give a direct interval proof in
Section~\ref{sec:construction}.

\section{The gaps between binary expansions}\label{sec:gaps}

To see why the dimension is \(1/2\), we let the size of the gaps
vary while keeping the binary scale fixed. Choose \(b>1\) and put
\[
 w_n(t)=\frac{2^{-n}}{1-tb^{-n}},\qquad 0<t<b,\qquad
 q=2b=2^p,\qquad p=1+\log_2 b .
\]
Thus \(b=2\) gives the original list and \(p=2\). We use \(F_A(t)\)
for the sum over \(A\) with the chosen \(b\) understood.
Write \(T_n=\sum_{i>n}w_i\) and \(G_n=w_n-T_n\).
In the geometric series for \(w_n\), the constant term \(2^{-n}\)
is exactly the sum of the later constant terms. Every higher power of
\(t\) contributes a positive difference. In fact
\begin{equation}\label{eq:gap}
 G_n(t)=\sum_{j\ge1}t^j(2b^j)^{-n}
                    \left(1-\frac1{2b^j-1}\right)>0.
\end{equation}
On any compact subinterval of \((0,b)\) this gives
\begin{equation}\label{eq:scales}
 T_n\asymp 2^{-n},\qquad
 G_n\asymp q^{-n},\qquad
 w_n-2^{-n}\asymp q^{-n},\qquad w_n'\asymp q^{-n}.
\end{equation}
Here \(\asymp\) bounds a ratio above and below by positive constants.
These constants may depend on \(b\) and the compact interval. The lower
bound for \(G_n\) uses \(j=1\), and the upper bound follows by summing a
geometric series.

Think of \(A\) as its string of zeros and ones, with a one at each
chosen index. At the first place \(n\) where two strings disagree,
the string with digit one gives the larger sum by at least \(G_n\).
This proves uniqueness.
A prefix with sum \(S\) through \(n-1\) allows the interval
\([S,S+w_n+T_n]\) before we decide on term \(n\). The two choices leave
\[
           [S,S+T_n]\qquad\text{and}\qquad [S+w_n,S+w_n+T_n].
\]
Their common parent loses the open interval between them. Every point
of \([0,\sum_n w_n]\) outside the subsum set is lost in this way. Indeed,
a point surviving every stage determines nested intervals of lengths
\(T_n\to0\), hence a sum. As in \cite[Theorem~4]{Nitecki}, the \(2^n\)
disjoint intervals after \(n\) decisions have total length
\(2^nT_n=1+O(b^{-n})\). Thus the set of subsums has
length one for every shift.

Label each gap by the number \(z\) at which it closes when \(t=0\).
At step \(n\) these numbers are \(z=a/2^n\), with \(a\) odd and
\(0<a<2^n\). The upper endpoint \(U_z(t)\) uses the terminating binary
expansion of \(z\), and the lower endpoint \(L_z(t)\) uses the other
one. For example,
\[
    z=\tfrac58,\qquad
    U_z=w_1+w_3,\qquad L_z=w_1+\sum_{i>3}w_i.
\]
The first term moves both endpoints together. The third digit
determines the width of the gap.

In general, let \(d\) be the first one in the terminating expansion.
The other expansion begins its ones at \(d\) or, if \(d=n\), at
\(d+1\). Summing \eqref{eq:scales} gives
\begin{equation}\label{eq:motion}
 z\asymp 2^{-d},\qquad
 L_z-z\asymp U_z-z\asymp U_z'\asymp q^{-d},\qquad
 U_z-L_z=G_n\asymp q^{-n}.
\end{equation}
The two indices \(d\) and \(n\) can be arbitrarily far apart.

\section{The probability of missing a power of one half}\label{sec:dyadic}

We prove Theorem~\ref{thm:law} with \(b=2\). Finite nonempty sums are
strictly increasing functions of \(t\). For each of our targets we can
therefore discard countably many parameters and count only failures
caused by open gaps.

Put \(\varepsilon=2^{-m}\). Every one of the first \(m\) terms exceeds
\(\varepsilon\). Multiplying the remaining list by \(2^m\) gives the
same list at a smaller shift, since
\begin{equation}\label{eq:scale}
              2^m w_{m+i}(t)=w_i(\varepsilon t).
\end{equation}
We now seek the single target 1 at \(s=\varepsilon t\). We number
digits from the start of this shorter list, so digit \(n\) corresponds
to decision \(m+n\) in the original list. The new sum exceeds 1.
A failure means that a gap has moved across 1 from its starting
point \(z<1\).

\subsection{Locating the failures}

For either endpoint \(W_z\) write \(D=1-z\). The digits missing from
the corresponding expansion have binary weights summing to \(D\).
Their squares sum to at most \(D^2\) and their cubes to at most \(D^3\).
The full sums of squares and cubes are \(1/3\) and \(1/7\). Consequently,
uniformly in the label,
\begin{equation}\label{eq:expand}
 W_z(s)=z+s\bigl(\tfrac13+O(D^2)\bigr)
          +s^2\bigl(\tfrac17+O(D^3)\bigr)+O(s^3)
              \quad (0\le s\le 2\varepsilon).
\end{equation}
The remainder follows by geometric expansion of each weight. If
\(U_z(s)\ge1\), then \(D\le2\varepsilon/3+O(\varepsilon^2)<\varepsilon\)
for all large \(m\). Thus \(z\) has level \(n=m+k\) with \(k\ge1\), and
\[
      z=1-\frac{h}{2^{m+k}},\qquad
      h\text{ positive and odd},\qquad v=\frac{3h}{2^k}.
\]
This is decision \(2m+k\) in the original list. We have
\(D=\varepsilon v/3\). The number \(v\) is the first
approximation to the shift \(t\) at which the gap reaches the target.

Fix \(k,h\). If \(0<v<2\), both equations \(W_z(\varepsilon t)=1\)
have a unique solution in \((0,2)\) for all large \(m\), by
\eqref{eq:expand} and strict increase. Substituting first \(t=v+O(\varepsilon)\)
and then that estimate into the quadratic term gives for both solutions
\begin{equation}\label{eq:centre}
             t=v-\frac37v^2\varepsilon+O(\varepsilon^2).
\end{equation}
If \(v>2\), the gap eventually misses the target throughout the
parameter range. Equality \(v=2\) is impossible since \(3h\) cannot
be a power of two.

Let \(I_{m,k,h}\) be the interval of shifts in \((0,2)\) for which
\(L_z(\varepsilon t)<1<U_z(\varepsilon t)\), interpreted as empty for
an invalid label. At its left endpoint \(t_-\) in the case \(0<v<2\),
the lower sum is short by precisely
\[
       G_{m+k}(\varepsilon t_-)
       =\tfrac23\varepsilon t_-4^{-(m+k)}
                  +O\bigl(\varepsilon^2 8^{-(m+k)}\bigr).
\]
Its speed as a function of \(t\) is
\(\varepsilon(1/3+O(\varepsilon))\) by the same series as in
\eqref{eq:expand}. Dividing the shortfall by the speed gives
\begin{equation}\label{eq:length}
     \lim_{m\to\infty}4^m |I_{m,k,h}|=2v\,4^{-k}
                        \qquad (0<v<2).
\end{equation}
For example, \(k=h=1\) gives \(v=3/2\). This single gap contributes
asymptotic length \((3/4)4^{-m}\). Here are its endpoints, truncated
to ten decimal places. Each time we halve the target, the interval lies
about half as far from \(3/2\) and has about a quarter of its previous
width.
\begin{center}
\begin{tabular}{rcc}
\toprule
\(m\) & Left endpoint & Right endpoint\\
\midrule
10 & \(1.4990592100\) & \(1.4990599239\)\\
11 & \(1.4995293813\) & \(1.4995295599\)\\
12 & \(1.4997646346\) & \(1.4997646793\)\\
\bottomrule
\end{tabular}
\end{center}
The program \texttt{checks/check.py} in the verification archive
bounds both roots by bisection.

\subsection{Adding the intervals}\label{sec:adding}

There is a uniform bound even when the interval meets the edge of the
parameter range. Indeed \(D<\varepsilon\) leaves at most \(2^k\)
choices for \(h\). For each, the derivative of the lower sum with
respect to \(t\) is at least \(\varepsilon/4\), since its first digit
is one for large \(m\). Throughout the failure interval the lower sum
is within \(O(\varepsilon 4^{-(m+k)})\) of 1. Thus the sum of the
lengths at fixed \(k\), multiplied by \(4^m\), is \(O(2^{-k})\).

For fixed \(m\) the gaps are disjoint at every shift. We can now add
\eqref{eq:length} and divide by 2 for the uniform probability.
There are \(N_k=(2^k-(-1)^k)/3\) positive odd integers \(h<2^{k+1}/3\),
as one sees by reducing \(2^k\) modulo 3. Their sum is \(N_k^2\).
Substituting \(v=3h/2^k\) into \eqref{eq:length} therefore gives
\begin{equation}\label{eq:constant}
 \lim_{m\to\infty}4^m\Pr(D_m)
 =3\sum_{k\ge1}8^{-k}N_k^2
 =\frac13\left(1+\frac25+\frac17\right)=\frac{18}{35}.
\end{equation}
The interval in the table has probability asymptotic to
\((3/8)4^{-m}\), half its length. Thus, conditional on \(D_m\),
the probability that the shift lies in this one interval tends to
\((3/8)/(18/35)=35/48\), about \(73\%\). By \eqref{eq:centre} the
interval approaches \(3/2\) from the left. This calculation says
nothing about failure at \(t=3/2\) itself.

For the union over \(m+j\), \(j\ge0\), first keep only finitely many
triples \((j,k,h)\). Distinct pairs \((k,h)\) give distinct limiting
centres \(v\) by oddness. For the same pair and different \(j\), the
second term in \eqref{eq:centre} becomes
\(-3v^2 2^{-j}\varepsilon/7\). The separation is therefore of order
\(\varepsilon\), whereas each interval has length \(O(\varepsilon^2)\).
All the retained intervals are eventually disjoint. The uniform bound
above limits the contribution for each \(j,k\), after multiplication
by \(4^m\), to \(O(4^{-j}2^{-k})\). We may let the finite cutoffs tend
to infinity. This multiplies \eqref{eq:constant} by
\(\sum_{j\ge0}4^{-j}=4/3\), proving Theorem~\ref{thm:law}.
\hfill\(\square\)

\subsection{Where and when a failure occurs}\label{sec:locations}

Suppose we learn only that \(2^{-m}\) has no infinite representation.
How much can we infer about the shift? The calculation for the interval
in the table gives the whole limiting distribution. For each \(k\ge1\)
and positive odd \(h\) with \(v=3h/2^k<2\), put mass
\[
                  \nu(\{v\})=\frac{35}{18}\,v4^{-k}
\]
at \(v\). By \eqref{eq:constant} these masses sum to one. The points
are dense in \((0,2)\), since the mesh at level \(k\) is \(6/2^k\).
Conditionally on \(D_m\), the shift converges in distribution to \(\nu\).
Indeed, for a continuous function \(\varphi\) on \([0,2]\), weighting
each interval by \(\varphi(t)\) multiplies its limiting contribution
by \(\varphi(v)\). The summable bound in Section~\ref{sec:adding}
still applies with a factor \(\max|\varphi|\).

Now suppose we learn only that \emph{some} halving from \(m\) onwards
fails. Write \(B_m=\bigcup_{j\ge0}D_{m+j}\). On \(B_m\), let \(J_m\)
be the least \(j\ge0\) for which \(2^{-(m+j)}\) fails. In the limit,
the shift and \(J_m\) are independent. The shift still has law \(\nu\),
and the offset \(j\) has probability \((3/4)4^{-j}\).

To see why, let \(R_m\) count the failures from \(m\) onwards.
The excess of the expected count over the probability of any failure is
\[
 \mathbb E\bigl[(R_m-1)_+\bigr]
    =\sum_{j\ge0}\Pr(D_{m+j})-\Pr(B_m)=o(4^{-m})
\]
by Section~\ref{sec:adding}. Thus, given \(B_m\), the probability of
exactly one failure tends to one. In counting failures with weights
\(\varphi(t)\), discarding all but the first costs at most
\(\max|\varphi|\) times this excess in expectation. For each fixed
\(j\ge0\) we therefore have
\[
  \mathbb E\bigl[\varphi(t)\mathbf1_{\{J_m=j\}}\mid B_m\bigr]
        \longrightarrow
   \frac{(18/35)4^{-j}}{24/35}\int\varphi\,d\nu
       =\frac34\,4^{-j}\int\varphi\,d\nu .
\]
The probabilities on the right sum to one when \(\varphi=1\), which
gives the asserted joint limit.

\section{How large are the exceptional sets?}\label{sec:gauge}

Return to \(b>1\), \(q=2b=2^p\) and \(w_n(t)=2^{-n}/(1-tb^{-n})\).
Fix a countable subfield \(K\) of \(\R\) containing \(b\), for instance
\(K=\Q(b)\). Then \(K(w_n(t))=K(t)\) for every \(n\). Consider the
following two sets of parameters in \((0,b)\).
\begin{align*}
 \mathcal T&=\{t:\text{every infinite subsum is transcendental over }K(t)\},\\
 \mathcal E&=\{t:\text{some positive real }x\text{ algebraic over }K(t)
        \text{ has infinitely many}\\[-2pt]
        &\hspace{46mm}\text{halvings }x/2^m\text{ with no infinite representation}\}.
\end{align*}
Every shift in \(\mathcal T\) fails for \(x=1\), so
\(\mathcal T\subseteq\mathcal E\). Even if we only exclude infinite
rational subsums, we still get a set between these two extremes.

To distinguish sets of the same dimension, let \(f\) be a positive
continuous nondecreasing function of \(r>0\) near zero, with
\(f(r)\to0\) as \(r\downarrow0\) and \(f(r)/r\) nonincreasing in \(r\).
Write \(\HH^f\) for the Hausdorff measure that charges \(f(r)\) for a
covering interval of length \(r\). We take the infimum of the total
charge over countable covers by intervals of length at most \(\rho\),
then let \(\rho\downarrow0\). The ratio condition gives
\(f(Cr)\le C f(r)\) for fixed \(C\ge1\) and small \(r\).

\begin{theorem}\label{thm:gauge}
The set \(\mathcal T\) is residual. For every nonempty open interval
\(J\subseteq(0,b)\) and every \(\mathcal T\subseteq S\subseteq\mathcal E\),
\[
  \HH^f(S\cap J)=
  \begin{cases}
  0      &\text{if }\displaystyle\sum_{n\ge1}2^n f(q^{-n})<\infty,\\[3pt]
  \infty &\text{if }\displaystyle\sum_{n\ge1}2^n f(q^{-n})=\infty .
  \end{cases}
\]
Only the tail of the series matters. In particular
\(\dim_{\rm H}(S\cap J)=1/p\).
\end{theorem}

For \(f(r)=r^s\), \(0<s\le1\), the test is a geometric series with
ratio \(2^{1-ps}\). With \(s=1\) it gives Lebesgue measure zero for
\(\mathcal E\). Taking \(b=2\) and \(K=\Q\) therefore gives
Theorem~\ref{thm:main}. At the critical dimension the test distinguishes even
logarithmic factors. For \(b=2\) the charge
\(f(r)=\sqrt r/(\log(1/r))^\gamma\) gives the series
\(\sum_n (n\log 4)^{-\gamma}\), hence infinite measure for
\(\gamma\le1\) and zero for \(\gamma>1\).

As another example of an intermediate set, fix a single positive
\(x\in K\) and consider just the shifts where \(x/2^m\) lacks an
infinite representation for infinitely many \(m\). The whole test
still applies. In particular the exceptional shifts for the sequence
in Theorem~\ref{thm:law} already have the same size, in this sense,
as those for all algebraic targets together.

\section{Covering the shifts that miss infinitely many halvings}
\label{sec:upper}

Suppose \(\sum_n2^nf(q^{-n})<\infty\). Our goal is
\(\HH^f(\mathcal E)=0\). We will cover failures by intervals of finite
total charge, counting each possible failure separately. A point that
belongs to infinitely many of the intervals then has to lie in every
tail of the cover. Those tails have arbitrarily small total charge and
their largest lengths tend to zero.

\subsection{A countable family of moving targets}\label{sec:branches}

Although the field varies, a countable list of positive real analytic
functions \(g\), each defined on an open interval, suffices to give all
the target values. Each satisfies a nonzero polynomial equation
\(P(t,g(t))=0\) over \(K\). To see this, first consider \(t\)
transcendental over \(K\). Take a minimal polynomial for the target
over \(K(t)\) and clear denominators. Its derivative in the value
variable is nonzero at the target by separability. The implicit function
theorem gives an analytic graph in a neighbourhood of this point in the
plane. For each polynomial we need only countably many neighbourhoods,
since the plane has a countable base. There are countably many such
polynomials. At parameters algebraic over \(K\), the targets themselves
are algebraic over \(K\), so we add the countably many positive constants
of this kind.

Fix one graph \(g\). We may set aside coincidences
\[
                   g(t)=2^m F_B(t),\qquad B\text{ finite},
\]
at isolated points, since there are only countably many. An identity
on the graph would make \(g\) rational as a function of \(t\). It can
occur for at most one value of \(m\). Indeed, the poles of a nonempty
finite sum determine \(B\), since each term has its own pole at \(b^n\).
The residue at any one of them then determines the multiplier \(2^m\).
One halving cannot affect infinitely many failures.

Work on compact intervals in the domain of \(g\), with \(g\) bounded
above and bounded away from zero. In the nonconstant case also bound
\(|g'|\) away from zero. Countably many intervals suffice apart from
the isolated zeros of \(g'\) in that case. For all large \(m\) the target
\(2^{-m}g(t)\) lies between zero and the whole sum. It remains to cover
its visits to the open gaps.

\subsection{When the target moves}

Suppose \(g\) is nonconstant. If a gap with label \(z\) contains
\(2^{-m}g(t)\), both endpoints have size comparable to \(2^{-d}\)
by \eqref{eq:motion}, where \(d\) is the first one of \(z\). Thus
\(d=m+O(1)\), and its level \(n\) satisfies \(n\ge m-O(1)\). At that
level there are \(O(2^{n-m})\) candidates, since \(z=O(2^{-m})\).

The target moves faster than any of these endpoints. Indeed,
\(U_z'=O(q^{-m})=o(2^{-m})\), so \(U_z-2^{-m}g\) has derivative of
constant sign and magnitude at least \(c2^{-m}\) for all large \(m\).
At a visit its value is between zero and \(G_n=O(q^{-n})\).
One interval of length \(O(2^m q^{-n})\) therefore covers all visits
for this pair \(m,z\).

To measure this interval on the scale \(q^{-k}\) used in
Theorem~\ref{thm:gauge}, put \(k=n-\lfloor m/p\rfloor\).
Then \(k\ge(1-1/p)m-O(1)\), and
\[
        2^m q^{-n}\le q\,q^{-k},\qquad
        2^{n-m}\le 2^k\,2^{-(1-1/p)m}.
\]
The total charge for large \(m\) is bounded by a constant times
\[
       \sum_m 2^{-(1-1/p)m}\sum_{k\ge1}2^k f(q^{-k})<\infty .
\]

\subsection{When the target stands still}\label{sec:grid}

For a constant \(g=x>0\), the speed available is only
\(U_z'\asymp q^{-m}\). With \(k=n-m\) a visit costs an interval of
length \(O(q^{-k})\). Charging \(O(2^k)\) such intervals for each \(m\)
would give a divergent bound. We show that \(O(2^k)\) intervals
at fixed \(k\) suffice \emph{over all halvings}.

The gap lies strictly above its binary label, and both endpoints have
risen by amounts comparable to \(q^{-m}\). Thus \eqref{eq:motion} gives
\begin{equation}\label{eq:delta}
           c b^{-m}\le x-2^m z\le C b^{-m},\qquad c>0 .
\end{equation}
At level \(n=m+k\), the rescaled label \(2^m z\) is an odd multiple
of \(2^{-k}\). Thus all halvings use the same grid. There are
\(O(2^k)\) possible points of this grid between
0 and \(x\), since \(k\) is bounded below. For each point, the positive
distance to \(x\) in \eqref{eq:delta} leaves at most
\(1+\log_b(C/c)\) possible integer values of \(m\). Each determines
\(z\). Consequently bounded \(k\) accounts for just finitely many
visits per parameter, and the charge for all remaining intervals is
\(O(\sum_k 2^k f(q^{-k}))\).

This proves the zero assertion of Theorem~\ref{thm:gauge}. The argument
for a constant used only \(x>0\). Any prescribed countable list of
positive real targets can also be included by adjoining it to \(K\)
at the outset.

\section{Excluding algebraic values for all infinite selections}
\label{sec:avoid}

We now want shifts where no infinite selection meets even one of the
graphs from Section~\ref{sec:branches}. For any fixed selection, isolated
intersections would be harmless. We need to rule out whole families of
selections on a common interval. The relevant length is the length of
a gap in the subsum set, converted to a distance along the parameter axis.

\subsection{From a contact to a crossing}

For an infinite \(A\), \(F_A\) cannot agree with an algebraic function
on any interval. As a function of a complex variable it is meromorphic
on the plane, with a simple pole at each \(b^n\) for \(n\in A\).
Indeed the tail converges locally uniformly away from the poles by
comparison with \(\sum_n 2^{-n}\). If \(P(t,F_A(t))\) vanished on an
interval, the identity theorem would give a meromorphic identity.
Dividing by the highest power of \(F_A\) in \(P\) and approaching
each pole would force the nonzero leading coefficient polynomial to
vanish at infinitely many points.

At any coincidence \(F_A(t)=g(t)\) the zero of \(F_A-g\) thus has some
finite order \(j+1\). In particular
\begin{equation}\label{eq:contact}
       F_A^{(j)}(t)=g^{(j)}(t),\qquad
       F_A^{(j+1)}(t)\ne g^{(j+1)}(t).
\end{equation}
A tangency of the original functions becomes a crossing after enough
differentiations. It matters that differentiating preserves the gaps.

In detail, put \(Q_j=2b^j\). The weights at derivative order \(j\) are
\[
   v_n(t)=w_n^{(j)}(t)=
        \frac{j!\,Q_j^{-n}}{(1-tb^{-n})^{j+1}} .
\]
Their tails are \(O(Q_j^{-n})\) on compact parameter intervals. For
\(j\ge1\), \(v_{n+i}/v_n\le Q_j^{-i}\) and \(Q_j>2\), so the tail
is at most \(v_n/(Q_j-1)\). Together with \eqref{eq:scales} this gives
\begin{equation}\label{eq:derivative-gap}
       v_n-\sum_{i>n}v_i\ \ge\ c_j
       \begin{cases}
          q^{-n} & (j=0),\\
          Q_j^{-n} & (j\ge1)
       \end{cases}
       \qquad (c_j>0).
\end{equation}
Only for \(j=0\) is the gap smaller in order than the tail.

\subsection{A countable family of closed sets}

A cylinder \(C\) is the set of all strings with a given finite prefix.
It includes the strings that eventually become zero. Endow the space
of strings with the topology of agreement on longer and longer prefixes.
It is compact by a diagonal argument. The uniform tail bounds imply
that every \(F_A^{(j)}(t)\) is jointly continuous in the string and
the parameter on compact intervals.

Fix \(g,j\), a cylinder \(C\) and a closed interval \(I\) of positive
length with rational endpoints inside the domain of \(g\). Write
\(H_A=F_A^{(j)}-g^{(j)}\). Keep this choice if on \(C\times I\)
all \(H_A'\) have the same sign and
\begin{equation}\label{eq:slope}
                  0<\lambda\le |H_A'|\le\Lambda
\end{equation}
for some constants \(\lambda,\Lambda\). For each retained choice mark
the closed set
\[
           Z=\{t\in I:H_A(t)=0\text{ for some }A\in C\}.
\]
Closedness follows by compactness of \(C\times I\). By continuity, every
contact in \eqref{eq:contact} belongs to one such set. There are only
countably many choices. Including finite strings keeps the sets closed
and allows us to truncate a witnessing string. An identity for a finite
string cannot satisfy \eqref{eq:slope}.

\begin{lemma}\label{lem:hole}
For each retained choice there is a constant \(a>0\) such that every
sufficiently short interval of length \(h\) in \((0,b)\) contains a
closed interval of length at least \(a h^p\) disjoint from \(Z\).
\end{lemma}

\begin{proof}
We may work inside \(I\). An interval meeting its boundary has a
subinterval of at least a quarter of its length inside \(I\) or outside
it, and outside there is nothing to prove.

If the middle half of the given interval misses \(Z\), we are done.
Otherwise take a witness \(H_A(t_0)=0\) there. Move in the direction
in which all the functions \(H_B\), \(B\in C\), increase. Our first
aim is to reach a zero for a \emph{finite} string. A lower string can
agree with an infinite witness for arbitrarily many places. Once we
truncate at \(n\), every lower string must differ in the first \(n\)
places, so we can bound the gap below our sum.

Choose \(n\) minimal with \(M Q_j^{-n}\le\lambda h/8\), where
\(M Q_j^{-n}\) bounds the tail of the \(v_i\) after \(n\).
Thus \(Q_j^{-n}\asymp h\), and for small \(h\) the truncation
\(B=A\cap[1,n]\) still belongs to \(C\). At \(t_0\) we have
\(-\lambda h/8\le H_B(t_0)\le0\). By \eqref{eq:slope} we reach
a zero \(t_1\) of \(H_B\) within distance \(h/8\).

At \(t_1\) any string in \(C\) below \(B\) in binary order first
differs at a one of \(B\), at some \(k\le n\). Its value of \(H\)
is negative by at least the gap at \(k\) in \eqref{eq:derivative-gap}.
This gives a separation of order at least \(h^p\) when \(j=0\), since
\(q^{-n}=(2^{-n})^p\), and at least \(h\) in order when \(j\ge1\).
If \(B\) is the minimum of its cylinder there are no lower strings.

Move a little farther. For distances between \(a h^p\) and \(2a h^p\),
with \(a>0\) small enough, the upper bound in \eqref{eq:slope}
keeps every lower string negative. The string \(B\) and all higher
strings give positive values by the lower bound. These distances
stay within the original interval and give the required closed interval.
\end{proof}

The complements of the sets \(Z\) are open and dense. Their intersection
is dense by the Baire category theorem and is contained in \(\mathcal T\).
This proves the residual assertion. To recover the interval experiment on the first page, remove also
the countably many shifts giving a positive rational by a finite
selection. The resulting set is still dense. For any fixed positive
rational the shifts admitting it by \emph{any} selection form a
relatively closed set, by compactness of the string space and joint
continuity. Its complement is therefore open and dense, as required.
We next use the lengths in Lemma~\ref{lem:hole} to measure the
intersection.

\section{Keeping the full Hausdorff measure}\label{sec:construction}

At scale \(2^{-n}\), Lemma~\ref{lem:hole} supplies one interval of
length comparable to \(2^{-pn}\) in each cell. Keeping just one scale
at each stage can lose the borderline case where the charge at a single
scale tends to zero but the sum over scales diverges. We keep several
scales together. The key is to control the mass of a short interval
that meets children from many different scales.

This is the setting of mass transference, where coverage at one scale
gives Hausdorff measure at a smaller one, and of large intersection,
where the conclusion survives countably many requirements. See
Beresnevich and Velani \cite[Theorem~2]{BV}, Durand
\cite[Sections~5 and 6.3]{Durand} and He
\cite[Theorems~2.4 and 2.5]{He}. For the uniform supply of intervals
here we give the construction directly.

\begin{lemma}\label{lem:intersection}
Let \(O_1,O_2,\ldots\) be open subsets of an open interval \(J\).
Fix \(p>1\). For each \(i\), suppose that every sufficiently short
interval of length \(h\) in \(J\) contains a closed interval of
length \(a_i h^p\) in \(O_i\), where \(a_i>0\).
If \(\sum_n2^n f(2^{-pn})=\infty\), then
\(\HH^f(\bigcap_i O_i)=\infty\).
\end{lemma}

\begin{proof}
Fix a closed interval \(P_0\) of positive length inside \(J\), small
enough for the conditions on \(f\), and a number \(M>0\). We construct
a probability measure on a compact subset of \(P_0\cap\bigcap_i O_i\)
such that every sufficiently short interval \(B\) satisfies
\begin{equation}\label{eq:mass}
                      \mu(B)\le C f(|B|)/M
\end{equation}
with an absolute constant \(C\). Summing this inequality over a
sufficiently fine cover shows that the cover costs at least \(M/C\).

\paragraph{Choosing the scales.}
At stage \(i\), use the middle half of each dyadic cell of length
\(2^{-n}\) to obtain a closed child in \(O_i\) of length
\(\ell_n=c_i2^{-pn}\), where \(0<c_i\le\min(1,2^{-p}a_i)\).
Take \(n\) sufficiently large throughout this stage.
Since \(f(c_i r)\ge c_i f(r)\), the series
\(\sum_n2^n f(\ell_n)\) still diverges.

A test interval of length \(r\) contains at most \(r2^n\) whole cells
at level \(n\), but it may meet two more cells at its ends. To control
these two extra charges across many levels, we thin the scales.
We keep an infinite set of indices \(\mathcal N\), at least eight
apart, for which
\begin{equation}\label{eq:thin}
 \sum_{n\in\mathcal N}2^n f(\ell_n)=\infty,\qquad
 \sum_{\substack{n\in\mathcal N\\\ell_n\le r}} f(\ell_n)\le 4 f(r).
\end{equation}
Indeed, group the indices by
\(2^{-u-1}< f(\ell_n)\le 2^{-u}\) and keep the last index in each
occupied group. The entire contribution of a group to the first sum
was at most four times its last term by geometric summation. In the
second sum the surviving charges lie at most one to a group and are
at most \(f(r)\), giving the stated bound. Finally keep one residue
class modulo eight on which the first series diverges.

\paragraph{Filling a parent.}
Let \(P\) have length \(L\). Start sufficiently far out in \(\mathcal N\)
that \(\ell_n<\min(L/4,2^{-n}/4)\) and \(2\cdot2^{-n}<L/8\).
At each successive index use every cell contained in \(P\) that misses
the concentric triples of all children already chosen in this parent.
Here a triple is the interval with the same centre and three times
the length. Children at any one level lie in the middle halves of their
cells. Thus any two children of \(P\) are separated by at least the
larger of their lengths.

At each index at least \(L2^n/2\) cells remain available. To see this,
the boundary of \(P\) costs at most \(2\cdot2^{-n}\) in length.
At most \(L2^{n'}\) children came from any earlier index \(n'\).
Their triples together over all earlier indices cost at most
\(3L\sum_{n'}2^{n'}\ell_{n'}\), less than \(L/8\) by starting late
since \(p>1\). Rounding each triple
out to whole cells costs at most
\[
      2L\sum_{n'<n,\ n'\in\mathcal N}2^{n'-n}
                      \le\frac{2L}{2^8-1}.
\]
We can therefore stop after a finite set of levels \(\mathcal N_P\)
when the children \(D\) satisfy
\begin{equation}\label{eq:fund}
 S(P):=\sum_D f(|D|)\ge M,\qquad
 S(P)\ge \tfrac{L}{2}\sum_{n\in\mathcal N_P}2^n f(\ell_n).
\end{equation}
Give \(P_0\) mass one and each child mass
\(\mu(D)=\mu(P) f(|D|)/S(P)\). In particular
\(\mu(D)\le f(|D|)/M\) for every child.
Repeating inside each child gives the claimed probability measure
on the nested intersection, since lengths tend to zero and every
stage has finite branching.

\paragraph{Testing a short interval.}
Follow the unique chain meeting \(B\) in the support of the measure
until \(B\) meets the support in at least two children of one parent \(P\).
If this never happens then \(\mu(B)=0\), by the bound along a single
chain. Otherwise write \(r=|B|\). By separation all children met in
this way have length at most \(r\). At level \(n\) there are at most
\(2+r2^n\) of them. The two terms in this count call for the two
different estimates \eqref{eq:thin} and \eqref{eq:fund}. They give
\[
 \mu(B)\le\frac{\mu(P)}{S(P)}
 \left(8f(r)+r\sum_{n\in\mathcal N_P}2^n f(\ell_n)\right)
 \le\frac{8 f(r)}M+2\mu(P)\frac rL .
\]
For \(r\le L\) and \(P\ne P_0\), the last term is at most
\(2 f(r)/M\) by monotonicity of \(f(r)/r\). If \(r>L\) we can use
\(\mu(B)\le\mu(P)\le f(r)/M\) directly for a nonroot parent.
For \(P=P_0\) take \(r\) sufficiently small that
\(f(r)/r\ge M/|P_0|\). This is possible because the ratio tends to
infinity. A bounded ratio would give a convergent series by \(p>1\).
This proves \eqref{eq:mass}, and \(M\) was arbitrary.
\end{proof}

Apply Lemma~\ref{lem:intersection} in any open \(J\subseteq(0,b)\) to
the complements in \(J\) of the closed sets in Section~\ref{sec:avoid}.
Their intersection lies in \(\mathcal T\). This proves the infinity
assertion and completes Theorem~\ref{thm:gauge}.

\section{Changing the generator}\label{sec:change}

There is a further choice hidden in the comparison with the field
generated by the terms. For example, \(t\) and \(t/2\) generate the
same field. In the Mersenne case \eqref{eq:scale} already shows that
either both shifts admit an infinite sum in this field or neither
does. In one direction remove the first term if present and double
the rest. In the other direction shift every index up by one.

Does the answer usually stay the same when we replace \(t\) by
\(\sqrt t\)? The terms now generate a different field for transcendental
\(t\), but both fields have the same real algebraic closure.
Let \(R_t\) denote the field of real numbers algebraic over \(\Q(t)\). For transcendental
\(t\), consider all transcendental shifts \(u\in R_t\cap(0,2)\).
These include, for example, \(t/3\) and \(\sqrt t\). For each of them
\(R_u=R_t\). Indeed, clearing denominators gives a polynomial relation
between \(t\) and \(u\) over \(\Q\). Since \(u\) is transcendental,
this is still a nonzero polynomial in \(t\) over \(\Q(u)\).

\begin{corollary}\label{cor:field}
For almost every transcendental \(t\in(0,2)\), at \emph{every} such
shift \(u\), every positive \(x\in R_t\) has an infinite representation
after each sufficiently late halving. The threshold may depend on
\(u,x\).

The set of transcendental \(t\) for which no infinite subsum at
any such \(u\) belongs to \(R_t\) is residual and has Hausdorff
dimension \(1/2\) in every open subinterval of \((0,2)\).
\end{corollary}

\begin{proof}
Use the analytic graphs from Section~\ref{sec:branches} with \(K=\Q\)
to write \(u=g(t)\). A constant branch has algebraic value and so
can be omitted. Remove the countably many critical points and cover
the remaining graphs by countably many compact intervals on which
\(g\) and its inverse are Lipschitz and the values lie in \((0,2)\).
On each interval the inverse image of \(\mathcal E\) has measure zero.
This proves the first assertion.

For the second, pull back each closed set \(Z\) of
Section~\ref{sec:avoid} on each compact interval. Its inverse image
there is closed and satisfies Lemma~\ref{lem:hole}'s conclusion with
\(p=2\), since lengths change by factors bounded above and below.
At a boundary use a subinterval on one side as in that lemma.
We can also exclude each algebraic parameter and each discarded
critical point by a singleton, with the same interval property.
The Baire argument and Lemma~\ref{lem:intersection} now give residuality
and dimension at least \(1/2\) locally. Taking \(u=t\) supplies the
matching upper bound.
\end{proof}

The exclusion of algebraic \(u\) is important. Every \(R_t\) contains
1, whatever the choice of \(t\). The corollary makes no prediction
for that shift. Even the two probability estimates in
Theorem~\ref{thm:law} leave open whether a single \(2^{-m}\) has an
infinite representation at \(t=1\).

\section*{Verification}
Extract \texttt{typical-mersenne-shifts-checks.zip} and run
\texttt{python3 -I checks/check.py} from its top level. The
\href{https://github.com/twinheterodox/lambert-series-and-recurrences}{project repository}
indexes the papers and their verification files.
The program checks 648 cases of the gap estimates, brackets both ends
of 378 failure intervals in Section~\ref{sec:dyadic}, including the
three in the table, and checks the geometric sums in
\eqref{eq:constant} and the limiting mass \(35/48\).
The bounds for omitted terms are in
\texttt{checks/README.md}. The proofs require no computation.

An independent AI audit on 26 December 2026 checked the mathematics
and exposition of the eleven-page draft and reproduced its finite
calculations. Section~\ref{sec:locations} develops a further observation
from that review.

\end{document}